\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}

\DeclareMathOperator{\diag}{diag}

\allowdisplaybreaks[2]
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\title[Sharp thresholds for flexible GMRES]{Optimal inner tolerances and breakdown thresholds for flexible GMRES}
\subjclass[2020]{Primary 65F10, 65F08; Secondary 65F35, 15A60}
\keywords{Flexible GMRES, variable preconditioner, Arnoldi process, Chebyshev polynomial, residual bound, breakdown, inner tolerance optimization}
\hypersetup{pdftitle={Optimal inner tolerances and breakdown thresholds for flexible GMRES},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
Flexible GMRES retains Chebyshev convergence for effective Hermitian operators in $[a,b]$, $a>0$, when their accumulated variation stays below $2a$ by a fixed fraction. We determine the least two-step variation permitting breakdown at every condition number. For inner residual tolerances with weighted logarithmic costs we solve the minimax work allocation problem by one scalar search. The allocation is optimal even against policies using the whole preceding Arnoldi history. A certificate from the small Arnoldi matrix and a restart bound cover further regimes.
\end{abstract}
\maketitle

\section{The variation estimate}

In one flexible GMRES cycle \cite{Saad} on $Ax=f$, start with a nonzero residual $r_0$ and $q_1=r_0/\|r_0\|$. At step $j$ choose a search vector $z_j$ and orthogonalize $w_j=Az_j$ against the Arnoldi vectors $q_1,\ldots,q_j$ to obtain $q_{j+1}$, unless the remainder vanishes. The residual norm is
\[
 \|r_m\|=\min_y\|r_0-W_m y\|,\qquad W_m=[w_1\ \cdots\ w_m].
\]
All statements are in the absence of rounding, with Euclidean vector norms and induced operator norms. Bounds are valid also at the step of a zero Arnoldi remainder. We call this a breakdown when the residual is nonzero.

Suppose $w_j=B_j q_j$ for Hermitian $B_j$ with $aI\preceq B_j\preceq bI$, $0<a<b$. The extensions $B_j$ need only exist along the realized run. The hypotheses hold, for instance, in the $A^{-1}$ inner product for positive definite $A$ and variable positive definite right preconditioners $M_j$ with $B_j=AM_j$ and
$aI\preceq A^{1/2}M_j A^{1/2}\preceq bI$. The inner product in that example must be used for Arnoldi and residual minimization. In general the theorem applies in any one fixed Hilbert space metric by a change of coordinates.

Write $c=(b+a)/2$, $h=(b-a)/2$ and let $T_m$ be the Chebyshev polynomial of the first kind. Put
\[
 V_m=\sum_{j=2}^m \|B_j-B_{j-1}\|.
\]
\begin{theorem}\label{th:variation}
For every defined step $m$,
\begin{equation}\label{eq:cheb}
 \frac{\|r_m\|}{\|r_0\|}\le
 \frac{T_m(1+V_m/(2h))}{T_m(c/h)} .
\end{equation}
In particular $V_m<2a$ precludes breakdown through step $m$. If $V_m\le2\theta a$ with $0\le\theta<1$ then
\[
 \frac{\|r_m\|}{\|r_0\|}\le
 2\exp\left(-\frac{m(1-\theta)}{\sqrt{b/a}}\right).
\]
For every $\xi>0$ there is a two-step breakdown with $V_2<(2+\xi)a$, for a suitable interval $[a,b]$.
\end{theorem}

A field-of-values analysis of flexible GMRES with approximate applications of a fixed reference preconditioner was given by G\"uttel and Nyman \cite{GN}. Variable preconditioning can eliminate the usual acceleration of conjugate gradients \cite{KL}. Here the controlled quantity is the length of the path of effective operators. The estimate retains the square-root dependence on the condition number, with no factor growing in the number of changes at fixed total variation.

\section{From the realized columns to a single operator}

\begin{lemma}\label{lem:cheb}
For a Hermitian contraction $H$ and an arbitrary matrix $D$ with $\|D\|\le t$,
\[
 \|T_m(H+D)\|\le T_m(1+t),\qquad m\ge0.
\]
The bound is optimal for each $m,t$.
\end{lemma}
\begin{proof}
Write $F_j=T_j(H+D)$. Variation of the three-term recurrence gives
\[
 F_m=T_m(H)+U_{m-1}(H)D+
  2\sum_{j=1}^{m-1}U_{m-1-j}(H)D F_j \qquad(m\ge1),
\]
where $U_i$ are the second-kind Chebyshev polynomials. This follows by induction from $F_1=H+D$ and $F_{j+1}=2HF_j-F_{j-1}+2DF_j$. The sine formula gives $\|U_i(H)\|\le i+1$, while $\|T_m(H)\|\le1$. The resulting scalar majorant is attained at $H=1,D=t$, since every term is then nonnegative.
\end{proof}

\begin{lemma}\label{lem:effective}
Let $Q_m=[q_1\ \cdots\ q_m]$. Suppose $W_m=(S+E)Q_m$ for $aI\preceq S\preceq bI$ and $\|E\|\le e$. Then
\begin{equation}\label{eq:effective}
 \frac{\|r_m\|}{\|r_0\|}\le\frac{T_m(1+e/h)}{T_m(c/h)} .
\end{equation}
If $e<a$ there is no breakdown at this step.
\end{lemma}
\begin{proof}
On these columns the Arnoldi process is precisely the process for $B=S+E$. Thus for every polynomial $p$ of degree at most $m$ and $p(0)=1$, the vector $p(B)r_0$ belongs to $r_0-\operatorname{range}W_m$, since $B^i r_0$ for $0\le i<m$ is in the column space of $Q_m$. Apply Lemma~\ref{lem:cheb} to the polynomial
\[
 p(z)=T_m((c-z)/h)/T_m(c/h).
\]
If $e<a$, $B$ is injective. At a zero remainder $B$ preserves the span of $Q_m$, so its image there contains $r_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:variation}]
Put $\Delta_j=B_j-B_{j-1}$ and let $\Pi_j$ project onto $q_j,\ldots,q_m$. The essential cancellation is
\[
 S=\tfrac12(B_1+B_m),\qquad
 E=\sum_{j=2}^m \Delta_j(\Pi_j-I/2).
\]
Then $(S+E)q_i=B_i q_i$ by telescoping. Since $\|\Pi_j-I/2\|=1/2$, we have $\|E\|\le V_m/2$. Lemma~\ref{lem:effective} proves \eqref{eq:cheb}. For the exponential estimate use $T_m(x)=\cosh(m\operatorname{arcosh}x)$ for $x\ge1$. The derivative of $\operatorname{arcosh}$ decreases, so the difference of its values at $c/h$ and $1+\theta a/h$ is at least $(1-\theta)a/\sqrt{c^2-h^2}$.

For sharpness take $a=1$, $A=I$, $r_0=e_1$ and $u=(e_1+e_2)/\sqrt2$, $v=(e_1-e_2)/\sqrt2$. In the basis $(u,v)$ put
\[
 C=I+\diag(\epsilon,(1+\epsilon)^2/\epsilon),
 \quad D=\begin{pmatrix}0&1+\epsilon\\1+\epsilon&0\end{pmatrix}.
\]
Set $B_1=C-D$ and $B_2=C+D$. Both matrices dominate $I$ by the determinant test, and $V_2=2+2\epsilon$. The operator taking $e_i$ to $B_i e_i$ is diagonal in $(u,v)$ with diagonal $0,(1+\epsilon)^2/\epsilon-\epsilon$. Its first column gives a nonzero second Arnoldi direction parallel to $e_2$. Both outputs span just $v$, leaving relative residual $1/\sqrt2$. Choose $0<2\epsilon<\xi$.
\end{proof}

\section{A certificate from the small Arnoldi matrix}

Even if the inner solves are nonlinear, let $Q_+$ consist of the $m$ Arnoldi vectors and the next one if it exists. Write $W_m=Q_+F$, $Q_m=Q_+J$, so $J$ consists of the first $m$ coordinate columns.

\begin{theorem}\label{th:small}
The least possible $e$ in Lemma~\ref{lem:effective} is
\[
 e_*=\min_Y\{\|F-Y\|: J^*Y=Y^*J,\quad\|Y-cJ\|\le h\}.
\]
The program is semidefinite and its largest norm constraint has order at most $2m+1$. A feasible $Y$ suffices for an upper certificate.
\end{theorem}
\begin{proof}
Compress $SQ_m$ to $Q_+$ to get a feasible $Y$ with $\|F-Y\|\le\|E\|$. Conversely write $(Y-cJ)/h$ in blocks $[D^t\ G^t]^t$, with $D$ Hermitian. Since $G^*G\preceq I-D^2$, there is a contraction $K$ with $G=K(I-D^2)^{1/2}$. This follows by defining it on the range of the square root and extending by zero. Put $R=(I-D^2)^{1/2}$. The matrix
\[
 \begin{pmatrix}I&0\\0&K\end{pmatrix}
 \begin{pmatrix}D&R\\R&-D\end{pmatrix}
 \begin{pmatrix}I&0\\0&K^*\end{pmatrix}
\]
is a Hermitian contraction since the middle factor squares to $I$. Its first columns are the prescribed normalized columns. Extend by zero on the orthogonal complement of $Q_+$, multiply by $h$ and add $cI$ to get $S$. Now $E=Q_+(F-Y)Q_m^*$ has precisely the claimed norm and action. The usual block matrix representation of an operator norm gives the size bound.
\end{proof}

A cheap candidate is obtained by symmetrizing the leading square block of $F-cJ$ and scaling the whole resulting matrix to have norm at most $h$, then adding $cJ$. At a completed step the residual itself is available. The usefulness of this certificate is to diagnose a lack of symmetry or spectral control from the products already paid for, or to compute a common bound for all prefixes by using the same extension.

\section{Restarts}

\begin{corollary}\label{cor:restart}
Fix $0<\theta<1$ and set
$m=\lceil\sqrt{b/a}\log(4)/(1-\theta)\rceil$. Restart after every $m$ steps or immediately before the next change would bring the current cycle variation above $2\theta a$, whichever comes first. If the changes are known before accepting the next application, then after $N$ steps with total variation $V$ the relative residual is at most
\[
 2^{-\max(0,\lfloor N/m\rfloor-\lfloor V/(2\theta a)\rfloor)}.
\]
\end{corollary}
\begin{proof}
Each completed length-$m$ cycle halves the residual. Each short cycle except a final unfinished cycle accounts for more than $2\theta a$ of variation when the change which triggered the restart is included. These charges are disjoint. An unfinished cycle has length below $m$ and none of the short cycles increases the residual. Counting steps gives the claim.
\end{proof}

\section{The two-step threshold at fixed condition number}

\begin{theorem}\label{twostep}
With the spectral interval $[a,b]$ fixed, two-step breakdown is impossible if $b/a<3+2\sqrt2$. Otherwise the smallest possible $V_2$ giving breakdown is
\[
 \frac{a+b-\sqrt{(a+b)^2-8ab}}{2}.
\]
\end{theorem}
\begin{proof}
Write $C=(B_1+B_2)/2$, $D=(B_2-B_1)/2$. At breakdown the two columns are dependent. Thus $Cx=Dy$ for unit vectors $x,y$ obtained by changing the sign of the second coefficient in an Arnoldi linear combination. Averaging $(B_j-aI)(bI-B_j)\succeq0$ gives $D^2\preceq(C-aI)(bI-C)$. Put $s=\langle x,Cx\rangle$. Then
\[
 s^2=|\langle Dx,y\rangle|^2\le\langle x,D^2x\rangle\le(s-a)(b-s).
\]
The discriminant gives the threshold. Also $V_2=2\|D\|\ge2s$. Take $s$ at the smaller root and, in the $(u,v)$ basis in the proof of Theorem~\ref{th:variation}, take $C=\diag(s,a+b-s)$ and $D$ off-diagonal with entries $s$. The eigenvalues of $C\pm D$ are $a,b$. The column operator in that basis is $\diag(0,a+b-2s)$, giving the same nonzero residual as before.
\end{proof}

\section{Minimax work of variable inner solves}

Consider a separate model in which the solver requests a tolerance $0<\epsilon_j<1$ at cost $p_j\log(1/\epsilon_j)$, $p_j>0$, and receives any column with $\|w_j-q_j\|\le\epsilon_j$. This logarithmic cost describes the continuous work model for a linearly converging inner iteration. G\"uttel and Nyman \cite{GN2} obtain sharp residual bounds for constant tolerance. We optimize nonuniform tolerances with nonuniform prices, including adaptive policies. Require a relative reduction by a factor at most $e^{-\ell_j}$ at each step with $\ell_j>0$, and a final ratio at most $e^{-L}$ after $m$ steps. A solved system terminates early at no further charge. Assume the ambient dimension is at least $m+1$.

\begin{theorem}\label{work}
The least worst-case cost, allowing arbitrary history dependence, is the minimum of
\[
 \sum_{j=1}^m p_j x_j-\tfrac12\sum_{j=1}^{m-1}p_{j+1}\log(1-e^{-2x_j})
 \quad\text{over}\quad x_j\ge\ell_j,\quad \sum_j x_j\ge L .
\]
A fixed optimal schedule is
\[
 \epsilon_j=e^{-x_j}\sqrt{1-e^{-2x_{j-1}}},\qquad x_0=+\infty .
\]
The convex minimum is found by a single monotone scalar search.
\end{theorem}
\begin{proof}
While the system is unsolved, let $s_j=\|r_j\|/\|r_{j-1}\|$, $s_0=0$. At step $j$ project orthogonally off the preceding output columns. Within the first $j$ Arnoldi directions the remaining space is spanned by the unit residual $u=r_{j-1}/\|r_{j-1}\|$. The projection of $q_j$ equals a multiple of $u$ of modulus $d=\sqrt{1-s_{j-1}^2}$. Indeed for $j>1$, the residual direction is in the plane of the previous unit residual and $q_j$, and its overlap with that previous residual is $s_{j-1}$ by orthogonal projection.

Change the phase of $u$ to put the projected center at $du$. If $\epsilon_j\ge d$, the adversary can cancel that projection, preventing progress. Otherwise the new residual ratio is the sine of the angle to the projected output and is at most $\epsilon_j/d$ by distance to its line. This value is attained. With $s=\epsilon_j/d$, choose the projected output
\[
 d(1-s^2)u+ds\sqrt{1-s^2}\,q_{j+1}
\]
using a new orthogonal direction, retaining all earlier output components of $q_j$. The change has norm $\epsilon_j$ and the next direction exists. These choices are possible even with real positive definite operators in $[1-\epsilon_j,1+\epsilon_j]$ on real data, by taking the identity plus $\epsilon_j$ times a Householder reflection mapping $q_j$ to the unit change.

Against any admissible policy make this worst choice at every step. Its realized $x_j=-\log s_j$ is feasible and the cost equals the displayed objective, proving the lower bound. Conversely the fixed schedule gives $s_j\le e^{-x_j}$ inductively, since the projected center norm is at least its planned value. This proves attainment.

For the scalar computation subtract $\lambda\sum x_j$ from the objective. For $0\le\lambda<\min p_j$, the minimizing coordinates are
\[
 x_j=\max\{\ell_j,\tfrac12\log(1+p_{j+1}/(p_j-\lambda))\},\quad
 p_{m+1}=0 .
\]
Use zero if it suffices, otherwise increase $\lambda$ until the sum reaches $L$. If only the last price is smallest and the limiting sum is too small, set $\lambda=p_m$ and add the shortfall to $x_m$. These choices minimize the separated Lagrangian and satisfy complementary slackness.
\end{proof}

For equal prices, common floor $\ell$ and $m>1$, take $x_m=\ell$ and all earlier $x_j$ equal to $\max\{\ell,\tfrac12\log 2,(L-\ell)/(m-1)\}$. The last solve can be cheaper since it has no effect on a subsequent projection. The proof also permits prescribed intermediate cumulative targets by adding the corresponding prefix inequalities to the convex program.

\end{document}